\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.86in,vmargin=0.83in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two restrictions on products of prime reciprocal sums},pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}

\begin{document}
\begin{center}
{\LARGE\bfseries Two restrictions on products\\[2pt]of prime reciprocal sums\par}
\vspace{7pt}
Sarvesh Kapre \quad December 15, 2026
\end{center}

\begin{abstract}
Suppose the reciprocal sums of two finite prime sets have product one.
If their union has 60 elements, its 59 smallest elements already have
reciprocal sum greater than two. We check the excluded range by two
integer enumerations of 17,008,215 families, one of which visits all
534,096,700 admissible pairs of final primes. Only eight supports pass
the residue tests through 103, and each fails a further test. Separately,
if all primes are odd, a certificate involving 326 equations over
$\mathbb F_2$ and a parity argument give a lower bound of 1,414 primes.
Neither restriction decides existence.
\end{abstract}

\section{The two restrictions}

For a finite set of primes $U$ write
\[
 s(U)=\sum_{r\in U}\frac1r,\qquad d(U)=\prod_{r\in U}r,\qquad
 n(U)=\sum_{r\in U}d(U)/r.
\]
Barbeau's question, recorded as Erd\H os problem 307 [1], asks if
$s(P)s(Q)=1$ is possible. Israel and Rosen [2] observed disjointness
and the lower bound of 59 primes respectively. Seva [3] described the
two-cycle version. Bado [4] developed congruence and discriminant
conditions. Bonfioli [5] examined the arithmetic derivative and
excluded 59 primes, including a Lean verification. We use this
background to study the next size, with a restriction on its last
prime, and give a separate verification for odd primes.

\begin{theorem}\label{two}
Let $s(P)s(Q)=1$ and $U=P\cup Q$.
\begin{enumerate}
\item If $|U|=60$ and $p=\max U$, then $s(U\setminus\{p\})>2$.
\item If $2\notin U$, then $|U|\ge1414$.
\end{enumerate}
\end{theorem}

For the first assertion, the case left over has no upper bound on the
last prime from reciprocal mass alone. In particular we do not deduce
$|U|\ge61$.

\paragraph{Common necessary conditions.}
For $r\in U$ only one summand in $n(U)$ is nonzero modulo $r$, so
$n(U)$ is coprime to $d(U)$. The same holds for each individual set.
Uniqueness of reduced positive fractions gives $n(P)=d(Q)$ and
$n(Q)=d(P)$, hence disjointness. Put $A=d(P)$ and $B=d(Q)$.
Both sets are nonempty. Thus $A\ne B$ and
\begin{equation}\label{square}
 d(U)=AB,\quad n(U)=A^2+B^2,\quad n(U)\pm 2d(U)=(A\pm B)^2.
\end{equation}
In particular $s(U)>2$. For each odd $r\in U$, reduction modulo $r$
in \eqref{square} gives the necessary condition
\begin{equation}\label{leg}
 \left(\frac{d(U)/r}{r}\right)=1 ,
\end{equation}
where parentheses denote the Legendre symbol. Indeed the surviving
cofactor equals the square of the other product modulo $r$.

\section{A finite search with 60 primes}

Suppose $U$ has 60 elements. Write $U=W\cup\{q,p\}$ with
$|W|=58$ and $m=\max W<q<p$. A nonempty prime set cannot have
reciprocal sum exactly two, by the reduced denominator above.
We exclude $s(W)+1/q<2$.

Let $r_i$ be the $i$th prime, $T_j=\sum_{i=1}^j1/r_i$. Exact
fraction comparison gives
\[
 T_{57}+3/607<2,\qquad T_{58}+2/1588<2,\qquad T_{61}-1/103<2.
\]
Since $2<s(U)<T_{57}+3/m$ we have $m<607$, hence $m\le601$.
Likewise $q<1588$ gives $q\le1583$. Omitting any prime at most 103
would leave a total at most $T_{61}-1/103$. Thus all first 27 primes
belong to $W$. These three comparisons are included in the direct
enumeration.

\paragraph{Exact limits on the last two primes.}
Put $D=d(W)$ and $E=2D-n(W)>0$. The two strict mass inequalities become
\[
             Eq>D,\qquad p(Eq-D)<Dq.
\]
Consequently the entire interval to be searched is
\begin{equation}\label{range}
 \max(m,D/E)<q<2D/E,\qquad
 q<p\le \left\lfloor\frac{Dq-1}{Eq-D}\right\rfloor.
\end{equation}
Both variables range over primes. The upper bound on $q$ uses $p>q$.
Writing $y=|A-B|$, the minus sign in \eqref{square} also gives
\[
 y^2=D(p+q)-Epq,\qquad (Ep-D)(Eq-D)=D^2-Ey^2 .
\]
For completeness, the programs can replace $D,E$ in the integer
inequalities by $L,L(2-s(W))$, where $L=\prod_{i=1}^{110}r_i$
is divisible by $D$. Strict comparison before rounding preserves
exactly the same admissible integers.

\paragraph{Coverage.}
The Rust search fixes $m$ in decreasing order among the 58th through
110th primes. It enumerates 57 smaller primes by excluding or
including each in turn. The other 57 reciprocals must sum to more
than $2-3/m$. If the current sum plus the largest possible remaining
reciprocals falls short of this strict target or equals it, every
continuation fails. This pruning preserves every admissible $W$.

The Python search starts with the first 27 primes. It appends 31
larger ones in increasing order. With $b$ base slots left and proposed
next index $i$, the remaining contribution, including both tails,
is at most
\[
       \sum_{h=i}^{i+b-2}1/r_h+3/r_{i+b-1}.
\]
For $b=1$ the first sum is empty. The upper bound decreases with $i$,
so the first failed test terminates that loop. At the last slot
this is exactly the base test $s(W)+2/m>2$.
Both enumerations traverse the prime interval for $q$ in \eqref{range}.
The Rust search can stop when the next prime after $q$ breaks the
upper bound on $p$, since $Dq/(Eq-D)$ is decreasing and that next
prime is increasing.

A family is a pair $(W,q)$ with at least one allowed prime $p$.
Before discarding any family on residue grounds, the programs check
its upper limit. The largest integer limit is $113\,698\,668$,
which is even. The preceding integer is prime.
The largest $q$ in any nonempty family is 1579.

\paragraph{Residue comparisons.}
Assign each prime a 26-bit word, with one bit per odd prime $r\le103$.
Set that bit for nonsquares modulo $r$ and use zero for the prime $r$
itself. By multiplicativity, \eqref{leg} at all these moduli requires
the exclusive-or of the 60 words to be zero. The Rust program sorts the
possible last primes by word, then checks order and the exact mass bound
inside the required group. The Python program instead visits each prime
in the admissible interval directly. Neither program needs an aggregate
Jacobi-symbol filter.
\[
\begin{array}{lr}
 \text{Bases passing the mass test}&2\,781\,524\\
 \text{Bases with an admissible pair}&2\,187\,973\\
 \text{Nonempty families}&17\,008\,215\\
 \text{Admissible full supports before residue tests}&534\,096\,700\\
 \text{Supports passing the first 26 tests}&8
\end{array}
\]
Both searches give the following complete list. In the hexadecimal
mask, bit $i-1$ marks membership of $r_i$ in $W$. The last column
is a prime of the support at which the symbol in \eqref{leg} is $-1$.
\[
\begin{array}{lrrr}
 W &q&p&r\\ \hline
 \mathrm{0000000000003b5bffffffffffff}&353&12361793&107\\
 \mathrm{000000000000467fffffffffffff}&523&4380461&109\\
 \mathrm{00000000000125fcffffffffffff}&347&907&107\\
 \mathrm{0000000000021eadffffffffffff}&347&1303&113\\
 \mathrm{000000000002913fffffffffffff}&373&7433&107\\
 \mathrm{000000000008117fffffffffffff}&587&809&109\\
 \mathrm{00000000001140fbffffffffffff}&419&569&107\\
 \mathrm{000000000021ac59ffffffffffff}&353&389&107
\end{array}
\]
A separate integer check reconstructs each support, checks primality
and both strict inequalities, and verifies the displayed failure by
Euler's criterion. In every row both candidate squares in
\eqref{square} also fail integer square tests. This proves the first
assertion by finite computation.

\section{All primes odd}

Let $u_i=r_{i+1}$ and $H_j=\sum_{i=1}^j1/u_i$. We have
$H_{1411}<2<H_{1412}$. For a union of 1,412 odd primes, the first
1,174 odd primes, through 9479, are forced: omitting any one of
them gives at most $H_{1412}-1/9479+1/u_{1413}<2$.
The largest element must be smaller than $1/(2-H_{1411})$,
whose floor is 15,592. These inequalities use exact rational arithmetic.

Write $F$ for the forced set and $V$ for the 643 possible remaining
primes from 9491 through 15,583. Let $x_v$ be the indicator of selecting
$v\in V$. For distinct primes write $\chi_r(v)=0$ for a square modulo
$r$ and $1$ otherwise. Equation \eqref{leg} at each $r\in F$ gives
\[
       \sum_{v\in V}\chi_r(v)x_v
       =\sum_{u\in F\setminus\{r\}}\chi_r(u)\pmod 2 .
\]
The supplied certificate selects 326 distinct rows. Adding them cancels
all 643 coefficients and leaves right side one. Thus the system is
inconsistent even before requiring exactly 238 selections.
The checker also reconstructs a contradiction from scratch by binary
elimination. This excludes 1,412. Finally $n(P)=B$ is odd, and the
summands in $n(P)$ are odd, so $|P|$ is odd. The same holds for $Q$.
Disjointness gives even total size, proving the second assertion.

\section*{Verification and authorship}
The \href{https://github.com/sarveshkapre/discoveries/tree/e03411be15f5652b0f4019d95c9c7cb767920327/solves/erdos307-reciprocal-primes}{proof package} includes Rust and Python sources,
the row certificate, Lean files and a transcript. The 60-prime
enumeration is external to Lean. The module \emph{PairSectorBound}
proves the algebraic estimates. The all-odd Lean theorem starts with
the original reciprocal-product hypothesis and uses eight generated
native-decision axioms for finite checks, in addition to the standard
axioms. Replay retains this compiler dependency. The Python certificate
is a separate check. The accompanying lemmas about the remaining
one-prime case do not establish an exhaustive search there.

Sarvesh Kapre directed the work. OpenAI Codex contributed the
derivations, programs, Lean proofs, checks and writing of this preprint.
The credited earlier observations are used as background.

\end{document}